\documentclass[11pt]{amsart}
\usepackage[margin=1.12in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,enumitem}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cW}{\mathcal{W}}
\newcommand{\eps}{\varepsilon}
\title[$I_2<2I_1$ for the Skyrme problem]{The inequality $I_2<2I_1$ for the Skyrme problem\\ and the existence of a minimiser of degree two}
\author{Aiden Smith}
\date{16 November 2026.  Programs, data and logs: see Appendix \ref{app:files}}

\begin{document}
\pagestyle{plain}
\begin{abstract}
Let $I_k$ be the infimum of the Skyrme energy $\int_{\R^3}|\nabla\phi|^2+|A(\phi)|^2\,\dd x$ among finite-energy maps
$\phi:\R^3\to S^3$ of degree $k$.  By a theorem of Esteban, $I_k$ is achieved as soon as $I_k<\sum_iI_{d_i}$ for every
decomposition of $k$ into at least two nonzero integers $d_i$; this is known for $k=\pm1$.  We prove, with computer
assistance, that
\[I_2\ \le\ 2.358835\cdot12\pi^2\ <\ 2.378324\cdot12\pi^2\ \le\ 2\,I_1 ,\]
so that $I_2$ is achieved.  The upper bound is the energy of an explicit axially symmetric map.  The lower bound,
$I_1\ge1.189162\cdot12\pi^2$ (Faddeev's bound is $12\pi^2$), comes from an inequality on the level sets of the distance
between $\phi$ and the antipode of its value at infinity, which combines the coarea formula, the degree and the
isoperimetric inequality of $\R^3$ and reduces the question to a one-dimensional variational problem.  The analytic part of
the proof is written out in full; the two numbers are evaluated with interval arithmetic.  The proof has not yet been
checked by anyone but the author.
\end{abstract}
\maketitle

\section{Introduction}
\subsection{The problem}
We use the setting and the notation of Esteban \cite{Es2}.  For $\phi:\R^3\to S^3\subset\R^4$ let
\[\cE(\phi)=\int_{\R^3}|\nabla\phi|^2+|A(\phi)|^2\,\dd x,\qquad A(\phi)=(\partial_i\phi\wedge\partial_j\phi)_{1\le i<j\le3},\qquad
X=\{\phi:\ \cE(\phi)<\infty\},\]
\[d(\phi)=\frac1{2\pi^2}\int_{\R^3}\det(\phi,\nabla\phi)\,\dd x,\qquad I_k=\inf\{\cE(\phi):\ \phi\in X,\ d(\phi)=k\}.\]
The degree $d(\phi)$ is an integer for every $\phi\in X$ \cite{EM}.  A reflection of $\R^3$ changes the sign of $d$ and not
$\cE$, so $I_{-k}=I_k$.  By \cite[Proposition 2]{Es2},
\begin{equation}\label{eq:fadd}
12\pi^2|k|\ \le\ I_k\ \le\ 12\sqrt2\,\pi^2|k| ;
\end{equation}
the lower bound is Faddeev's.  The existence theory rests on the following criterion.

\begin{theorem}[Esteban {\cite[Theorem 1]{Es2}}]\label{thm:Es}
Let $k\ne0$.  If $I_k<\sum_{i=1}^JI_{d_i}$ for every decomposition $k=d_1+\dots+d_J$ with $J\ge2$ and
$d_i\in\Z\setminus\{0\}$, then $I_k$ is achieved.
\end{theorem}
For $k=\pm1$ the hypothesis follows from \eqref{eq:fadd}, so $I_{\pm1}$ is achieved \cite[Corollary 3]{Es2}; see also Lin and
Yang \cite{LY}.  For $|k|\ge2$ the hypothesis was left open in \cite{Es2}.

\subsection{Result}
\begin{theorem}[computer-assisted]\label{thm:main}
\[I_1\ \ge\ 1.189162\cdot12\pi^2\qquad\text{and}\qquad I_2\ \le\ 2.358835\cdot12\pi^2 .\]
In particular $I_2<2I_1$, with a margin of $0.0194\cdot12\pi^2$.
\end{theorem}
\begin{corollary}\label{cor:exist}
$I_2$ and $I_{-2}$ are achieved: there is $\phi\in X$ with $d(\phi)=2$ and $\cE(\phi)=I_2$.
\end{corollary}
\begin{proof}
Let $2=d_1+\dots+d_J$ with $J\ge2$, $d_i\ne0$.  If all $d_i$ are positive, the decomposition is $1+1$ and
$I_2<2I_1$ by Theorem \ref{thm:main}.  Otherwise some $d_i\le-1$, hence $\sum_i|d_i|\ge4$ and, by \eqref{eq:fadd},
$\sum_iI_{d_i}\ge4\cdot12\pi^2>I_2$.  Theorem \ref{thm:Es} applies.  The case $k=-2$ follows by reflection.
\end{proof}
The two inequalities of Theorem \ref{thm:main} are proved independently of each other: the first is Theorem
\ref{thm:lower} (Sections \ref{sec:level} and \ref{sec:oned}), the second is Proposition \ref{prop:upper}
(Section \ref{sec:upper}).  Nothing is assumed, or learnt, about the minimisers themselves.

\subsection{Idea of the proof}
\emph{Upper bound.}  We write down a Lipschitz map of degree two, given by two piecewise bilinear functions of the polar
coordinates $(r,\vartheta)$ and equal to a constant outside a ball, and bound its energy from above.

\emph{Lower bound.}  Faddeev's bound follows from the pointwise inequality $|\nabla\phi|^2+|A(\phi)|^2\ge6|\det(\phi,\nabla\phi)|$,
in which equality requires $\dd\phi$ to be an isometry.  It is not attained, because $\R^3$ and $S^3$ are not locally isometric
\cite{Man}, but the pointwise argument does not say by how much it fails.  We quantify the failure through the isoperimetric
inequality.  Let $\phi\in X$ have degree one and value $e$ at infinity, and let $\theta(x)$ be the distance in $S^3$ between
$\phi(x)$ and $-e$.  For almost every $\tau\in(0,\pi)$ three things are true of the level set $\{\theta=\tau\}$:
it is mapped onto the geodesic sphere of radius $\tau$ about $-e$ with degree one, so that the Jacobian of $\phi$ along it
integrates to at least $c(\tau)=4\pi\sin^2\tau$; it bounds the set $\{\theta<\tau\}$, so that its area $A(\tau)$ is at least
that of the ball with the same volume $v(\tau)$; and the volume grows at least at the rate
$M(\tau)=\int_{\{\theta=\tau\}}|\nabla\theta|^{-1}$.  The energy carried by the level set, per unit of $\tau$, is bounded below
in terms of $A$, $c$ and $M$ only (Theorem \ref{thm:level}).  If one could take $A=M=c$, one would recover exactly
Faddeev's bound.  This is what the isoperimetric inequality forbids: then $v(\tau)=\int_0^\tau c$ would be the volume of a
geodesic ball of $S^3$, and a region of $\R^3$ with that volume has boundary area strictly larger than $c(\tau)$.
What remains is a variational problem for the single function $v(\tau)$.  We bound its value from below by a
dynamic-programming recursion (Section \ref{sec:oned}), each step of which is an elementary inequality proved by hand
(Lemma \ref{lem:step}, Proposition \ref{prop:ind}); a program evaluates the recursion.

\subsection{What the computer does, and what has to be trusted}\label{ss:trust}
Proved by hand, in this paper: Corollary \ref{cor:exist}; the level-set inequality (Theorem \ref{thm:level}); all
inequalities used for the one-dimensional problem (Lemmas \ref{lem:W}--\ref{lem:step}, Proposition \ref{prop:ind}); the degree and the
energy density of the trial map (Lemmas \ref{lem:deg2}, \ref{lem:G}).
Done by machine:
\begin{enumerate}[leftmargin=2em,label=(\roman*)]
\item the recursion of Proposition \ref{prop:ind} on a grid of $261$ levels and $7877$ cells (Theorem \ref{thm:lower}), about
$3\cdot10^7$ applications of Lemma \ref{lem:step};
\item an upper bound for the integral of an explicit function of two variables over $472\,704$ boxes
(Proposition \ref{prop:upper}).
\end{enumerate}
Both use interval arithmetic: after every $+,-,\times,/$ on double precision numbers the result is moved outward by one
unit in the last place, which encloses the exact result if these operations are correctly rounded (IEEE~754).  Sines,
cosines, $\pi$ and cube roots are not taken from a library on trust (Section \ref{ss:arith}).  What has to be trusted is the
correctness of about $1100$ lines of Python (four files), of the floating-point unit, and of the function
\texttt{nextafter}.  The numerical optimisations that \emph{found} the trial map and the multipliers of the recursion are
not part of the proof: any other choice would also give valid, possibly weaker, bounds.  The runs listed in Appendix \ref{app:files} were repeated from clean
copies of the programs on 16 November 2026 and gave the same output.

\subsection{Related work and status}
Esteban \cite{Es1,Es2} and Lin and Yang \cite{LY} reduce existence to strict inequalities between the $I_k$ and obtain it for
$k=\pm1$.  Manton, Schroers and Singer \cite{MSS} show that two well-separated Skyrme solitons attract each other after a
suitable relative rotation when the orders of their leading multipoles differ by at most two, and Schroers \cite{Sch}
discusses to what extent this, together with Esteban's criterion, gives the existence of minima.  These arguments start from
solutions of the Euler--Lagrange equations that are regular enough to have a multipole expansion, which, as far as the author
could find, is not known for minimisers in $X$.  A recent paper on a related model describes existence for the Skyrme energy as
established for degrees $\pm1$ \cite{MSS24}.  To the author's knowledge the inequality $I_2<2I_1$ and the existence of a
minimiser of degree two had not been proved; the search of the literature was limited to web searches in November 2026 and
may have missed relevant work.  For the lower bound, the author found only Faddeev's bound in this role for the energy
without potential (Harland \cite{Har} improves it when a pion mass term is present).  The idea of slicing and using a sharp
inequality on each slice was suggested by a recent paper of S.~Li on $p$-harmonic maps \cite{Li}, which concerns a different
problem.

\emph{How this paper was produced.}  The mathematics, the programs and the text were produced by the author working with
an AI assistant (Claude, Anthropic).  No other person has checked them.  ``Proved'' below means that a complete argument is
written down here, not that it has survived independent scrutiny.

\section{The level-set inequality}\label{sec:level}
\subsection{Notation and statement}
Let $e=(1,0,0,0)$ and $\Theta(u)={\rm dist}_{S^3}(u,-e)\in[0,\pi]$.  For $u\ne\pm e$ let $\nu(u)\in T_uS^3$ be the unit vector
$\nabla_{S^3}\Theta(u)$, and $H_u=\nu(u)^\perp\subset T_uS^3$ the tangent plane of the geodesic sphere $\{\Theta=\Theta(u)\}$,
which is a round sphere of area
\[c(\tau)=4\pi\sin^2\tau\qquad(\tau=\Theta(u)).\]
Further let
\[g(v)=(36\pi)^{1/3}v^{2/3},\qquad h_\kappa(D)=2\sqrt{(1+2D)(D^2+2D+\kappa)}\qquad(v,D,\kappa\ge0);\]
$g(v)$ is the area of the ball of volume $v$ in $\R^3$.
\begin{definition}\label{def:minorant}
A \emph{minorant} is a triple $(\alpha,\beta,\kappa)\in[0,\infty)^3$ with $\alpha+\beta D\le h_\kappa(D)$ for all $D\ge0$.
\end{definition}
Examples: $(2\sqrt\kappa,0,\kappa)$ for every $\kappa\ge0$, because $h_\kappa$ is increasing; and $(0,\beta,\kappa)$ for
$0\le\beta\le6$, $\kappa\ge0$, because $h_\kappa(D)^2\ge h_0(D)^2=36D^2+8D(D-1)^2$.

\begin{theorem}[level-set inequality]\label{thm:level}
Let $\phi\in X$ with $d(\phi)=1$ and $\phi-e\in L^6(\R^3)$, let $\theta=\Theta\circ\phi$ and $v(\tau)=|\{\theta<\tau\}|$.
Then $v(\tau)<\infty$ for $\tau<\pi$, and there are measurable functions $\eps,A,M:(0,\pi)\to[0,\infty)$ such that
\begin{enumerate}[leftmargin=2.4em,label=\textup{(\alph*)}]
\item $\cE(\phi)\ge\int_0^\pi\eps(\tau)\,\dd\tau$;
\item $v(\tau_2)-v(\tau_1)\ge\int_{\tau_1}^{\tau_2}M(\tau)\,\dd\tau$ for $0<\tau_1<\tau_2<\pi$;
\item $A(\tau)\ge g(v(\tau))$ for a.e.\ $\tau$;
\item for a.e.\ $\tau$: $\ \eps(\tau)\ge\alpha A(\tau)+\beta c(\tau)-\kappa M(\tau)$ for every minorant $(\alpha,\beta,\kappa)$.
\end{enumerate}
\end{theorem}
For a.e.\ $\tau$, $A(\tau)$ is the area of the level set $\{\theta=\tau\}$, $M(\tau)$ the integral of $|\nabla\theta|^{-1}$ over
it, and $\eps(\tau)$ the integral of $(|\nabla\phi|^2+|A(\phi)|^2)/|\nabla\theta|$ over it.

\begin{remark}\label{rem:fadd}
(1) Every $\phi\in X$ of degree $\pm1$ can be brought into the form required in Theorem \ref{thm:level} without changing
$\cE$: since $\nabla\phi\in L^2$ there is a constant $\phi_\infty$ with $\phi-\phi_\infty\in L^6$, and $|\phi_\infty|=1$ because
$|\phi|=1$; a rotation of $S^3$ moves $\phi_\infty$ to $e$ and changes neither $\cE$ nor $d$, and a reflection of $\R^3$
changes the sign of $d$.
(2) With the minorant $(0,6,0)$, (a) and (d) give $\cE(\phi)\ge6\int_0^\pi c=12\pi^2$, Faddeev's bound.  Any improvement comes
from (b) and (c).
(3) For the hedgehog, (a), (b) and (c) are equalities.
\end{remark}

\subsection{A pointwise inequality}
\begin{lemma}\label{lem:pw}
Let $\Pi\subset\R^4$ be a three-dimensional subspace, $\nu\in\Pi$ a unit vector, $H=\Pi\cap\nu^\perp$, and $F:\R^3\to\Pi$
linear with $a:=F^T\nu\ne0$.  Write $|\Lambda^2F|^2=\sum_{i<j}|Fe_i\wedge Fe_j|^2$, so that $|\Lambda^2\nabla\phi|^2=|A(\phi)|^2$.
Then $F$ maps $T:=a^\perp$ into $H$.  Let $D\ge0$ be the area factor of $F|_T:T\to H$.
Then $|\det F|=|a|\,D$ (determinant with respect to orthonormal bases of $\R^3$ and $\Pi$) and
\begin{equation}\label{eq:pw}
|F|^2+|\Lambda^2F|^2\ \ge\ |a|^2(1+2D)+2D+D^2 .
\end{equation}
Consequently, for every $\kappa\ge0$,
\begin{equation}\label{eq:pw2}
\frac{|F|^2+|\Lambda^2F|^2}{|a|}\ \ge\ h_\kappa(D)-\frac{\kappa}{|a|} .
\end{equation}
\end{lemma}
\begin{proof}
Let $n=a/|a|$ and $\tau_1,\tau_2$ an orthonormal basis of $T$.  Since $\langle\nu,F\xi\rangle=a\cdot\xi$, we have
$F\tau_i\in H$ and $Fn=|a|\nu+h$ with $h\in H$.  Write $G=F|_T$.  In the bases $(n,\tau_1,\tau_2)$ and $(\nu,\cdot,\cdot)$
the matrix of $F$ is block triangular, so $|\det F|=|a|\,|\det G|=|a|D$.  Next $|F|^2=|G|^2+|a|^2+|h|^2$ and
\[|\Lambda^2F|^2=|G\tau_1\wedge G\tau_2|^2+\sum_{i=1,2}\big||a|\,G\tau_i\wedge\nu+G\tau_i\wedge h\big|^2
=D^2+|a|^2|G|^2+\sum_{i=1,2}|G\tau_i\wedge h|^2,\]
because $G\tau_i\wedge\nu$ is orthogonal to $\Lambda^2H$ and $|G\tau_i\wedge\nu|=|G\tau_i|$.  Dropping the terms that
contain $h$ and using $|G|^2\ge2|\det G|=2D$ gives \eqref{eq:pw}.  Dividing \eqref{eq:pw} by $|a|$ and adding $\kappa/|a|$,
the arithmetic--geometric mean inequality gives $|a|(1+2D)+(D^2+2D+\kappa)/|a|\ge h_\kappa(D)$.
\end{proof}

\subsection{The degree formula}
Let $\omega$ be the volume form of $S^3$, so that $\det(\phi,\nabla\phi)\,\dd x=\phi^*\omega$.  It is integrable for $\phi\in X$,
because $|\det(\phi,\nabla\phi)|\le|\nabla\phi|\,|A(\phi)|$.
\begin{lemma}\label{lem:deg}
Let $\phi\in X$ with $\phi-e\in L^6(\R^3)$.  Then for every $\psi\in C(S^3)$
\[\int_{\R^3}\psi(\phi)\,\det(\phi,\nabla\phi)\,\dd x=d(\phi)\int_{S^3}\psi\,\omega .\]
\end{lemma}
\begin{proof}
By density we may take $\psi$ smooth.  Let $\bar\psi$ be its mean.  Since $H^3(S^3)=\R$, $(\psi-\bar\psi)\,\omega=\dd\beta$ for a
smooth $2$-form $\beta$ on $S^3$; subtracting an exact form we may assume $\beta(e)=0$.  Extend $\beta$ to a neighbourhood of
$S^3$ in $\R^4$ by pulling it back under the radial projection $u\mapsto u/|u|$; the extension
$\sum_{i<j}b_{ij}(u)\,\dd u^i\wedge\dd u^j$ is smooth, vanishes at $e$, so $|b_{ij}(u)|\le C|u-e|$, and $\phi^*$ of it and of its
differential are $\phi^*\beta$ and $\phi^*(\dd\beta)$.

\emph{Claim:} $\dd(\phi^*\beta)=\phi^*(\dd\beta)$ in the sense of distributions.  Indeed $\phi\in W^{1,2}_{\rm loc}\cap L^\infty$,
so $\dd\phi^i\wedge\dd\phi^j=\dd(\phi^i\,\dd\phi^j)$ (mollify $\phi$); these forms are closed, and they belong to $L^2$ because
$A(\phi)\in L^2$.  If $\eta\in L^2_{\rm loc}$ is a closed $2$-form and $f\in W^{1,2}_{\rm loc}\cap L^\infty$, then
$\dd(f\eta)=\dd f\wedge\eta$: this is true for smooth $f$, and if $f_\delta\to f$ in $W^{1,2}_{\rm loc}$ boundedly then
$f_\delta\eta\to f\eta$ in $L^2_{\rm loc}$ and $\dd f_\delta\wedge\eta\to\dd f\wedge\eta$ in $L^1_{\rm loc}$.  Apply this with
$f=b_{ij}(\phi)$.

Let $\chi_R$ be a cut-off function with $\chi_R=1$ on $B_R$, support in $B_{2R}$ and $|\nabla\chi_R|\le2/R$.  By the claim and
H\"older's inequality with exponents $6,2,3$,
\[\Big|\int\chi_R\,\phi^*(\dd\beta)\Big|=\Big|\int\dd\chi_R\wedge\phi^*\beta\Big|\le\frac CR\int_{B_{2R}\setminus B_R}|\phi-e|\,|A(\phi)|\,\dd x
\le C'\,\|\phi-e\|_{L^6(\R^3\setminus B_R)}\,\|A(\phi)\|_{L^2},\]
which tends to $0$ as $R\to\infty$.  Hence $\int\phi^*(\psi\omega)=\bar\psi\int\phi^*\omega=d(\phi)\int_{S^3}\psi\,\omega$.
\end{proof}
This is a variant of the argument of Esteban and M\"uller \cite{EM}; integrality of $d$ is not needed here.

\subsection{Proof of Theorem \ref{thm:level}}
\emph{Step 1: the function $\theta$.}  $\Theta$ is Lipschitz on $S^3$, so $\theta=\Theta\circ\phi\in W^{1,2}_{\rm loc}(\R^3)$.  We use its precise
representative.  For $\delta>0$ let $\Theta_\delta$ be a smooth function on $S^3$ with $\Theta_\delta=\Theta$ on
$\{\delta\le\Theta\le\pi-\delta\}$.  Two Sobolev functions have the same gradient a.e.\ on the set where they coincide;
applying this to $\theta$ and $\Theta_\delta\circ\phi$ we get
\begin{equation}\label{eq:chain}
\nabla\theta=(\nabla\phi)^T\nu(\phi)\quad\text{a.e.\ on }\{0<\theta<\pi\},\qquad \nabla\theta=0,\ \nabla\phi=0\quad\text{a.e.\ on }\{\phi=\pm e\}.
\end{equation}
Put $N=\{\nabla\theta=0\}$.  At a.e.\ $x\notin N$, Lemma \ref{lem:pw} applies to $F=\nabla\phi(x)$, $\Pi=T_{\phi(x)}S^3$,
$\nu=\nu(\phi(x))$, $a=\nabla\theta(x)$; let $D(x)$ be the corresponding area factor.  Moreover
$\det(\phi,\nabla\phi)=|\nabla\theta|\,J$ with a measurable $J$, $|J|=D$, a.e.\ outside $N$, and $\det(\phi,\nabla\phi)=0$ a.e.\ on
$N$ (on $N\cap\{0<\theta<\pi\}$ the image of $\nabla\phi$ lies in the plane $H_\phi$).

\emph{Step 2: coarea.}  By the co-area formula for precisely represented $W^{1,p}_{\rm loc}$ maps into $\R^m$, $p>m$ \cite{MSZ}
(here $m=1$, $p=2$), for every measurable $f\ge0$
\begin{equation}\label{eq:coarea}
\int_{\R^3}f\,|\nabla\theta|\,\dd x=\int_0^\pi\int_{\theta^{-1}(\tau)}f\,\dd\cH^2\,\dd\tau .
\end{equation}
Hence $\cH^2(\theta^{-1}(\tau)\cap N)=0$ for a.e.\ $\tau$, and a property that holds a.e.\ in $\R^3\setminus N$ holds
$\cH^2$-a.e.\ on $\theta^{-1}(\tau)$ for a.e.\ $\tau$.  Write $\Sigma_\tau=\theta^{-1}(\tau)\setminus N$ and define, for a.e.\ $\tau$,
\[A(\tau)=\cH^2(\Sigma_\tau),\qquad M(\tau)=\int_{\Sigma_\tau}\frac{\dd\cH^2}{|\nabla\theta|},\qquad
\eps(\tau)=\int_{\Sigma_\tau}\frac{|\nabla\phi|^2+|A(\phi)|^2}{|\nabla\theta|}\,\dd\cH^2 .\]
Formula \eqref{eq:coarea} with $f=(|\nabla\phi|^2+|A(\phi)|^2)\,|\nabla\theta|^{-1}\mathbf 1_{\R^3\setminus N}$ gives (a).

\emph{Step 3: volume.}  On $\{\theta<\tau\}$ we have $|\phi-e|=2\cos(\theta/2)\ge2\cos(\tau/2)$, so
$v(\tau)\le(2\cos(\tau/2))^{-6}\|\phi-e\|_{L^6}^6<\infty$.  Formula \eqref{eq:coarea} with
$f=|\nabla\theta|^{-1}\mathbf 1_{\{\tau_1\le\theta<\tau_2\}\setminus N}$ gives
$|\{\tau_1\le\theta<\tau_2\}\setminus N|=\int_{\tau_1}^{\tau_2}M$, which is (b); in particular $M<\infty$ a.e.

\emph{Step 4: isoperimetry.}  Since $\theta\in W^{1,1}_{\rm loc}$, the set $E_\tau=\{\theta<\tau\}$ has locally finite perimeter
for a.e.\ $\tau$ \cite[\S5.5]{EG}.  Let $Z$ be the set of points that are not Lebesgue points of $\theta$; it has zero
$2$-capacity, hence $\cH^2(Z)=0$ \cite[\S4.7, \S4.8]{EG}.  At a Lebesgue point where the precise value of $\theta$ differs from
$\tau$, the set $E_\tau$ has density $0$ or $1$, whereas it has density $\tfrac12$ at every point of its reduced boundary
\cite[\S5.7]{EG}.  Therefore $\partial^*E_\tau\subset\theta^{-1}(\tau)\cup Z$ and, for a.e.\ $\tau$,
\[A(\tau)=\cH^2(\theta^{-1}(\tau))\ \ge\ \cH^2(\partial^*E_\tau)=P(E_\tau)\ \ge\ g(|E_\tau|)=g(v(\tau)),\]
by the isoperimetric inequality for sets of finite perimeter and finite measure \cite[Chapter 14]{Ma}.  This is (c).

\emph{Step 5: flux.}  Let $\chi\in C_c(0,\pi)$.  By Lemma \ref{lem:deg} with $\psi=\chi\circ\Theta$, Step 1 and \eqref{eq:coarea},
\[\int_0^\pi\chi(\tau)\,c(\tau)\,\dd\tau=\int_{S^3}\chi(\Theta)\,\omega=\int_{\R^3}\chi(\theta)\det(\phi,\nabla\phi)\,\dd x
=\int_0^\pi\chi(\tau)\int_{\Sigma_\tau}J\,\dd\cH^2\,\dd\tau .\]
Hence $\int_{\Sigma_\tau}J\,\dd\cH^2=c(\tau)$ and $\int_{\Sigma_\tau}D\,\dd\cH^2\ge c(\tau)$ for a.e.\ $\tau$.

\emph{Step 6: proof of} (d).  Let $\tau$ be such that the conclusions of Steps 2--5 hold and $\eps(\tau),M(\tau)<\infty$, and let
$(\alpha,\beta,\kappa)$ be a minorant.  By \eqref{eq:pw2}, $\cH^2$-a.e.\ on $\Sigma_\tau$,
\[\frac{|\nabla\phi|^2+|A(\phi)|^2}{|\nabla\theta|}\ \ge\ h_\kappa(D)-\frac\kappa{|\nabla\theta|}\ \ge\ \alpha+\beta D-\frac\kappa{|\nabla\theta|} .\]
Integrating over $\Sigma_\tau$ and using Step 5 and $\beta\ge0$ we get $\eps(\tau)\ge\alpha A(\tau)+\beta c(\tau)-\kappa M(\tau)$.
With the minorant $(2,0,1)$ this shows $A(\tau)\le\tfrac12(\eps(\tau)+M(\tau))<\infty$.  \qed

\section{The one-dimensional problem}\label{sec:oned}
\subsection{Definition and first properties}
\begin{definition}\label{def:profile}
Let $0<\tau<\pi$ and $v\ge0$.  A \emph{profile from $(\tau,v)$} is a triple $(\eps,A,M)$ of measurable functions
$(\tau,\pi)\to[0,\infty)$ such that $\tilde v(s):=v+\int_\tau^sM$ is finite for every $s<\pi$ and, for a.e.\ $s$,
\[A(s)\ge g(\tilde v(s))\qquad\text{and}\qquad\eps(s)\ge\alpha A(s)+\beta c(s)-\kappa M(s)\ \text{ for every minorant }(\alpha,\beta,\kappa).\]
We put $\cW(\tau,v)=\inf\int_\tau^\pi\eps$, the infimum over all profiles from $(\tau,v)$.
\end{definition}
In the language of optimal control, $s$ is the time, $\tilde v$ the state, $M=\tilde v'$ the control, and the number
$\kappa$ in a minorant plays the role of the costate (the price of volume).
\begin{lemma}\label{lem:W}
\textup{(i)} $\cW(\tau,\cdot)$ is nondecreasing.
\textup{(ii)} If $(\eps,A,M)$ is a profile from $(\tau,v)$ and $\tau<\tau'<\pi$, then
$\int_\tau^\pi\eps\ge\int_\tau^{\tau'}\eps+\cW(\tau',\tilde v(\tau'))$.
\textup{(iii)} $I_1\ge\cW(\tau,0)$ for every $\tau\in(0,\pi)$.
\end{lemma}
\begin{proof}
(i) $g$ is increasing, so a profile from $(\tau,v_2)$ is a profile from $(\tau,v_1)$ if $v_1\le v_2$.  (ii) The restriction to
$(\tau',\pi)$ is a profile from $(\tau',\tilde v(\tau'))$.  (iii) Let $\phi\in X$, $d(\phi)=\pm1$, normalised as in Remark
\ref{rem:fadd}(1).  By Theorem \ref{thm:level}(b), $v(s)\ge v(\tau)+\int_\tau^sM$ for $s>\tau$, so by (c) and (d) the functions
$\eps,A,M$ of that theorem, restricted to $(\tau,\pi)$, form a profile from $(\tau,v(\tau))$.  By (a) and (i),
$\cE(\phi)\ge\cW(\tau,v(\tau))\ge\cW(\tau,0)$.
\end{proof}

\begin{lemma}[exterior bound]\label{lem:Xi}
For $0<\tau<\pi$ and $v\ge0$,
\[\cW(\tau,v)\ \ge\ \Xi(\tau,v):=4\pi(\pi-\tau)^2\,r(v),\qquad r(v)=\Big(\frac{3v}{4\pi}\Big)^{1/3} .\]
$\Xi(\tau,\cdot)$ is concave and nondecreasing.
\end{lemma}
\begin{proof}
For $v=0$ there is nothing to prove.  Let $v>0$ and let $(\eps,A,M)$ be a profile from $(\tau,v)$.  Then $\rho(s):=r(\tilde v(s))\ge r(v)>0$ is nondecreasing and locally
absolutely continuous, with $\rho'=M/(4\pi\rho^2)$ a.e.  For a.e.\ $s$ and every $\kappa>0$ the minorant $(2\sqrt\kappa,0,\kappa)$
gives $\eps\ge2\sqrt\kappa\,g(\tilde v)-\kappa M=8\pi\sqrt\kappa\,\rho^2-\kappa M$.  If $M(s)=0$ this is impossible for large $\kappa$;
so $M>0$ a.e., and the choice $\sqrt\kappa=4\pi\rho^2/M$ gives $\eps\ge(4\pi\rho^2)^2/M=4\pi\rho^2/\rho'$.  For
$\tau<s_1<\pi$, by the Cauchy--Schwarz inequality,
\[(s_1-\tau)^2\le\int_\tau^{s_1}\frac{\rho^2}{\rho'}\,\dd s\int_\tau^{s_1}\frac{\rho'}{\rho^2}\,\dd s
\le\frac1{4\pi}\int_\tau^{\pi}\eps\ \cdot\Big(\frac1{\rho(\tau)}-\frac1{\rho(s_1)}\Big)\le\frac1{4\pi\,r(v)}\int_\tau^\pi\eps .\]
Let $s_1\to\pi$.
\end{proof}
($\Xi$ is the Dirichlet energy needed to bring $\theta$ from $\tau$ to $\pi$ outside a ball of volume $v$.)

\subsection{Minorants, and one step of the recursion}
\begin{lemma}\label{lem:cubic}
For all real $\alpha,\beta,\kappa,m,q$ and $D$,
\[h_\kappa(D)^2-(\alpha+\beta D)^2=8(D-m)^2(D+q)+q_2D^2+q_1D+q_0,\]
\[q_2=20-\beta^2-8(q-2m),\qquad q_1=8+8\kappa-2\alpha\beta-8(m^2-2mq),\qquad q_0=4\kappa-\alpha^2-8m^2q .\]
If $\alpha,\beta,\kappa,m,q\ge0$, $q_2\ge0$, $q_0\ge0$, and $q_1\ge0$ or $q_1^2\le4q_2q_0$, then $(\alpha,\beta,\kappa)$ is a
minorant.
\end{lemma}
\begin{proof}
Expand $h_\kappa^2=8D^3+20D^2+(8+8\kappa)D+4\kappa$.  Under the hypotheses the right-hand side is nonnegative for $D\ge0$, and
$h_\kappa$ and $\alpha+\beta D$ are nonnegative there.
\end{proof}

\begin{lemma}[one step]\label{lem:step}
Let $0<\tau_a=s_0<s_1<\dots<s_P=\tau_b<\pi$, $\Delta_l=s_l-s_{l-1}$ and $C_l=\int_{s_{l-1}}^{s_l}c$.  Let
$(\alpha_l,\beta_l,\kappa_l)$, $l=1,\dots,P$, be minorants, $a_l=\sum_{m>l}\alpha_m\Delta_m$, and let $\kappa\ge0$,
$\bar w>0$, $0\le\sigma\le g'(\bar w)$ be such that
\[\kappa_l\le\kappa+\sigma\,a_l\qquad(l=1,\dots,P).\]
Then for every $v\ge0$ and every profile $(\eps,A,M)$ from $(\tau_a,v)$ with $w:=\tilde v(\tau_b)\le\bar w$,
\begin{equation}\label{eq:step}
\int_{\tau_a}^{\tau_b}\eps\ \ge\ g(v)\sum_{l=1}^P\alpha_l\Delta_l+\sum_{l=1}^P\beta_lC_l-\kappa\,(w-v) .
\end{equation}
\end{lemma}
\begin{proof}
Let $w_l=\tilde v(s_l)$, so $v=w_0\le w_1\le\dots\le w_P=w$.  On $(s_{l-1},s_l)$,
$\eps\ge\alpha_lg(\tilde v)+\beta_lc-\kappa_lM\ge\alpha_lg(w_{l-1})+\beta_lc-\kappa_lM$, and
$g(w_{l-1})\ge g(v)+\sigma(w_{l-1}-v)$ because $g$ is concave and $v\le w_{l-1}\le\bar w$.  Integrating and summing,
\[\int_{\tau_a}^{\tau_b}\eps\ \ge\ g(v)\sum_l\alpha_l\Delta_l+\sum_l\beta_lC_l+\sigma\sum_l\alpha_l\Delta_l\,(w_{l-1}-v)-\sum_l\kappa_l\,(w_l-w_{l-1}) .\]
Since $w_{l-1}-v=\sum_{j<l}(w_j-w_{j-1})$, the third sum equals $\sum_j(w_j-w_{j-1})\,a_j$; and
$\sigma a_j-\kappa_j\ge-\kappa$, $w_j-w_{j-1}\ge0$.
\end{proof}
For $P=1$ this is the obvious bound with $g$ frozen at the beginning of the step.  With $P$ pieces the earlier pieces are
allowed larger multipliers $\kappa_l$, which recovers most of the growth of $g(\tilde v)$ during the step.  The point of
\eqref{eq:step} is that its right-hand side is affine in $w$ and concave in $v$.

\subsection{The recursion}
Fix levels $0<\tau_0<\tau_1<\dots<\tau_N<\pi$ and nodes $0=v_0<v_1<\dots<v_n$.  Let $\mathcal P_i$ be the set of functions
$W:[0,\infty)\to\R$ that are continuous and affine on each cell $[v_j,v_{j+1}]$, nondecreasing on $[0,v_n]$, equal to
$\Xi(\tau_i,\cdot)$ on $(v_n,\infty)$, and satisfy $W(v_n)\le\Xi(\tau_i,v_n)$.  Such a function is nondecreasing on $[0,\infty)$.

\begin{proposition}[induction step]\label{prop:ind}
Let $W_{i+1}\in\mathcal P_{i+1}$ with $W_{i+1}\le\cW(\tau_{i+1},\cdot)$, and $C=\int_{\tau_i}^{\tau_{i+1}}c$.  Fix a cell
$[v_j,v_{j+1}]$ and integers $j=J_0<J_1\le J_2\le\dots\le J_K\le n$.  For $k=1,\dots,K$ let
$\bar\alpha_k,\bar\beta_k,\kappa_k\ge0$ be such that
\begin{equation}\label{eq:Sk}
\int_{\tau_i}^{\tau_{i+1}}\eps\ \ge\ \bar\alpha_k\,g(v)+\bar\beta_k-\kappa_k\,(w-v)
\end{equation}
for every $v\ge0$ and every profile from $(\tau_i,v)$ with $w=\tilde v(\tau_{i+1})\le v_{J_k}$ \textup{(}Lemma \ref{lem:step} provides
such numbers\textup{)}.  Put $\psi_k(j')=W_{i+1}(v_{j'})-\kappa_kv_{j'}$ and, for $v\in[v_j,v_{j+1}]$,
\begin{align*}
b_1(v)&=\bar\alpha_1g(v)+\bar\beta_1+\min\Big\{W_{i+1}(v),\ \kappa_1v+\min_{j<j'\le J_1}\psi_1(j')\Big\},\\
b_k(v)&=\bar\alpha_kg(v)+\bar\beta_k+\kappa_kv+\min_{J_{k-1}\le j'\le J_k}\psi_k(j')\qquad(2\le k\le K),\\
b_\infty(v)&=6C+W_{i+1}(v_{J_K}) .
\end{align*}
Then $\cW(\tau_i,v)\ge\min\{b_1(v),\dots,b_K(v),b_\infty(v)\}$ on the cell.  This remains true if $b_1$ is replaced by
$6C+W_{i+1}(v)$, or $b_k$ $(k\ge2)$ by $6C+W_{i+1}(v_{J_{k-1}})$.  All these functions are concave on the cell.  Hence an
affine function that lies below each of them at $v_j$ and at $v_{j+1}$ lies below $\cW(\tau_i,\cdot)$ on the cell.
\end{proposition}
\begin{proof}
Let $(\eps,A,M)$ be a profile from $(\tau_i,v)$ and $w=\tilde v(\tau_{i+1})\ge v$.  By Lemma \ref{lem:W}(ii),
$\int_{\tau_i}^\pi\eps\ge\int_{\tau_i}^{\tau_{i+1}}\eps+W_{i+1}(w)$.
If $w\le v_{J_1}$, \eqref{eq:Sk} gives $\int_{\tau_i}^\pi\eps\ge\bar\alpha_1g(v)+\bar\beta_1+\kappa_1v+[W_{i+1}(w)-\kappa_1w]$.  The
bracket is continuous and piecewise affine in $w$ with breaks at the nodes, so on $[v,v_{J_1}]$ it is at least its value
at $w=v$ or at a node $v_{j'}$, $j<j'\le J_1$; this is $b_1(v)$.
If $v_{J_{k-1}}\le w\le v_{J_k}$ for some $k\ge2$, the same argument with the nodes $J_{k-1},\dots,J_k$ gives $b_k(v)$.
If $w\ge v_{J_K}$: $(0,6,0)$ is a minorant, so $\int_{\tau_i}^{\tau_{i+1}}\eps\ge6C$, and
$W_{i+1}(w)\ge W_{i+1}(v_{J_K})$ because $W_{i+1}$ is nondecreasing; this is $b_\infty$.  The alternatives follow in the same way from
$w\ge v$, respectively $w\ge v_{J_{k-1}}$.  Concavity: $g$ is concave, $W_{i+1}$ is affine on the cell, and a minimum of
affine functions is concave.
\end{proof}

\begin{theorem}[computer-assisted]\label{thm:lower}
$\cW(\tau_0,0)\ge140.83872$ for $\tau_0=0.1$.  Consequently, by Lemma \ref{lem:W}\textup{(iii)},
\[I_1\ \ge\ 140.83872\ >\ 1.189162\cdot12\pi^2 .\]
\end{theorem}
\begin{proof}[Proof \textup{(program \texttt{step\_cert.py})}]
\emph{Grid.}  Levels $\tau_0=0.1<\tau_1<\dots<\tau_N=\pi-0.04$, $N=261$, with
$\tau_{i+1}-\tau_i=\min(0.0289,\ 0.025\,\tau_i,\ 0.025\,(\pi-\tau_i))$; nodes $v_j=10^{-5}(1.004^j-1)/0.004$,
$j\le n=7877$, so that $r(v_n)\ge3000$.

\emph{Start.}  $W_N$ is the piecewise affine interpolant of lower bounds of $\Xi(\tau_N,v_j)$ (the program checks that they are
nondecreasing in $j$).  Since $\Xi(\tau_N,\cdot)$ is concave, $W_N\in\mathcal P_N$ and $W_N\le\cW(\tau_N,\cdot)$ by Lemma \ref{lem:Xi}.

\emph{Step.}  Given $W_{i+1}$, for each cell and each range $k$ the program chooses $J_k$ (with $J_k-j=1,2,3,4,6,8,11,16,\dots$)
and a multiplier $\kappa_k$, cuts the step into $P=6$ equal pieces, takes a lower bound $\sigma$ of
$g'(v_{J_k})=\tfrac23g(v_{J_k})/v_{J_k}$, defines $\kappa_l$ as $\kappa_k+\sigma a_l$ rounded down $(l=P,\dots,1)$, and
obtains minorants $(\alpha_l,\beta_l,\kappa_l)$ by verifying the hypotheses of Lemma \ref{lem:cubic} in interval arithmetic for a
proposed $(\alpha_l,\beta_l,m,q)$; if the verification fails it uses $(0,6(1-10^{-7}),\kappa_l)$.  This gives \eqref{eq:Sk} with
$\bar\alpha_k,\bar\beta_k$ lower bounds of $\sum_l\alpha_l\Delta_l$, $\sum_l\beta_lC_l$.  It then evaluates the functions of
Proposition \ref{prop:ind} (or their alternatives) at both ends of the cell, rounding down; a cell stops at the first $k$ for
which $6C+W_{i+1}(v_{J_k})$ is not smaller than the bounds found so far.  The value of $W_i$ at the node $v_j$ is
\emph{defined} as the minimum of the lower-end values for the cell $[v_j,v_{j+1}]$ and the upper-end values for the cell
$[v_{j-1},v_j]$; the value at $v_n$ is then replaced by its minimum with a lower bound of $\Xi(\tau_i,v_n)$, and the
nodal values are made nondecreasing by lowering.  By Proposition \ref{prop:ind} and Lemma \ref{lem:Xi}, $W_i\in\mathcal P_i$ and
$W_i\le\cW(\tau_i,\cdot)$.

\emph{Result.}  The program returns $W_0(0)=140.838721\ldots$; and $1.189162\cdot12\pi^2<140.83871$ because $12\pi^2<118.435253$.
\end{proof}
The choices of $J_k$, of $\kappa_k$ (a floating-point maximisation of the lower-end value of $b_k$) and of the proposed
minorants (tangents to the convex envelope of $h_{\kappa_l}$) are heuristic.  They influence the size of $W_0(0)$, not its
validity: whatever they are, the program only stores numbers for which the hypotheses of Proposition \ref{prop:ind} have been
verified.  No sampling is involved: Proposition \ref{prop:ind} covers every volume $v$ in a cell, every arrival volume $w\ge v$,
and Lemma \ref{lem:step} covers the whole interval $[\tau_i,\tau_{i+1}]$.

\begin{remark}[checks that are not part of the proof]\label{rem:checks}
(1) A second program, written earlier and sharing no code with the first (other interval routines, minorants certified by
Sturm sequences in exact rational arithmetic, a different step lemma, discontinuous piecewise affine functions on a moving
grid), gives $I_1\ge1.19204\cdot12\pi^2$.  (2) Floating-point solutions of the one-dimensional problem by shooting and by
dynamic programming give $\inf_v\cW\approx1.1921\cdot12\pi^2$.  The hedgehog has energy $\approx1.23145\cdot12\pi^2$; the
difference arises in (d) of Theorem \ref{thm:level} only, where the best minorant yields the convex envelope of the level
energy and not the level energy itself.  (3) On coarser grids the program gives smaller values ($1.1869$,
$1.1823$, rounded down), increasing with refinement.
\end{remark}

\section{The upper bound}\label{sec:upper}
\subsection{The map}
Let $0=r_0<\dots<r_N=R$ and $0=t_0<\dots<t_K=1$, and let $\varphi,\gamma$ be continuous functions on $[0,R]\times[0,1]$,
bilinear in $(r,t)$ on every cell $[r_i,r_{i+1}]\times[t_k,t_{k+1}]$, with
\begin{equation}\label{eq:bc}
\varphi(0,t)=1,\qquad\varphi(R,t)=0,\qquad\gamma(r,0)=0,\qquad\gamma(r,1)=1 .
\end{equation}
In polar coordinates $x=(r\sin\vartheta\cos\chi,\ r\sin\vartheta\sin\chi,\ r\cos\vartheta)$ put, for $r\le R$ and
$\vartheta=\tfrac\pi2t\le\tfrac\pi2$,
\[f=\pi\,\varphi(r,t),\qquad g=\tfrac\pi2\,\gamma(r,t),\qquad f(r,\pi-\vartheta)=f(r,\vartheta),\quad g(r,\pi-\vartheta)=\pi-g(r,\vartheta),\]
\begin{equation}\label{eq:U}
U=\begin{cases}\big(\cos f,\ \sin f\sin g\cos2\chi,\ \sin f\sin g\sin2\chi,\ \sin f\cos g\big)&(|x|\le R),\\[2pt]
(1,0,0,0)&(|x|>R).\end{cases}
\end{equation}
(In this section $g$ denotes this angle, not the function of Section \ref{sec:level}.)
The nodes and the nodal values are the double precision numbers stored in the file \texttt{trial\_c\_exact.npz}
($N=58$, $K=33$, $R=12$); they were found by minimising a quadrature approximation of the energy, and how they were found
plays no role.  The energy density of $U$ is concentrated on a torus.

\begin{lemma}\label{lem:deg2}
$U$ is Lipschitz, $U\in X$, and $d(U)=-2$.  Hence $I_2=I_{-2}\le\cE(U)$.
\end{lemma}
\begin{proof}
Away from the axis and the origin, $U$ is the composition of a smooth map with piecewise bilinear functions.  On the first
row of cells $g=\tfrac\pi2\gamma(r,t_1)\,t/t_1$, so $|\sin g|/\sin\vartheta$ is bounded; on the first column
$\pi-f=\pi(1-\varphi(r_1,t))\,r/r_1$ and $\partial_tf=O(r)$, so $|\sin f|/r$ and $|\partial_\vartheta f|/r$ are bounded.  Hence
$|\dd U|$ is bounded and $U$, being continuous, is Lipschitz; it is constant outside $B_R$, so $U\in X$.
In the coordinates $(f,g,\psi)\mapsto(\cos f,\sin f\sin g\cos\psi,\sin f\sin g\sin\psi,\sin f\cos g)$ of $S^3$ the volume
form is $\sin^2\!f\,\sin g\ \dd f\wedge\dd g\wedge\dd\psi$, and $\psi=2\chi$.  With $F(f)=\tfrac12(f-\sin f\cos f)$ and
$G(g)=-\cos g$,
\[2\pi^2d(U)=2\cdot2\pi\int_{[0,R]\times[0,\pi]}\dd(F\circ f)\wedge\dd(G\circ g)=4\pi\oint F(f)\,\dd G(g)
=4\pi\cdot\tfrac\pi2\,\big[G(0)-G(\pi)\big]=-4\pi^2\]
(Stokes' formula for Lipschitz functions on the rectangle in the $(r,\vartheta)$ plane): $F(f)=0$ on the edge $r=R$, $G(g)$ is
constant on the edges $\vartheta=0$ and $\vartheta=\pi$, and on the edge $r=0$, run from $\vartheta=\pi$ to $\vartheta=0$,
$F(f)=\pi/2$.
\end{proof}

\begin{lemma}\label{lem:G}
$\cE(U)=\dfrac{12\pi^2}{6}\displaystyle\int_0^R\!\!\int_0^1\Gamma\,\dd t\,\dd r$, where, with $s=\sin f$, $\varsigma=\sin g$, $w=\sin\vartheta$,
\begin{gather*}\Gamma=(P+s^2Q)\Big(w+\frac{4s^2\varsigma^2}{r^2w}\Big)+\frac{4s^2\varsigma^2}{w}+w\,s^2L^2,\\
P=r^2f_r^2+f_\vartheta^2,\qquad Q=r^2g_r^2+g_\vartheta^2,\qquad L=f_rg_\vartheta-f_\vartheta g_r .\end{gather*}
\end{lemma}
\begin{proof}
The pull-back of the metric of $S^3$ is $\dd f^2+s^2(\dd g^2+4\varsigma^2\dd\chi^2)$.  In the orthonormal coframe
$(\dd r,\ r\,\dd\vartheta,\ r\sin\vartheta\,\dd\chi)$ its matrix is block diagonal: a $2\times2$ block $B$ with
${\rm tr}\,B=(P+s^2Q)/r^2$ and $\det B=s^2L^2/r^2$, and the entry $\lambda=4s^2\varsigma^2/(r^2w^2)$.  Therefore
$|\nabla U|^2+|A(U)|^2={\rm tr}\,B+\lambda+\det B+\lambda\,{\rm tr}\,B$.  Multiply by the volume element
$2\pi r^2w\,\dd r\,\dd\vartheta$, and use $\dd\vartheta=\tfrac\pi2\dd t$ and the symmetry $\vartheta\mapsto\pi-\vartheta$.
\end{proof}

\begin{proposition}[computer-assisted]\label{prop:upper}
$\cE(U)\le2.358835\cdot12\pi^2$.
\end{proposition}
\begin{proof}[Proof \textup{(program \texttt{verify\_b2.py})}]
Every cell is cut into boxes $\mathcal B$.  On the cells with $i\ge1$ and $k\ge1$ the function $\Gamma$ is real analytic, and with
$z$ the centre of $\mathcal B$,
\begin{multline*}\int_{\mathcal B}\Gamma\ \le\ |\mathcal B|\,\Gamma(z)+\nabla\Gamma(z)\cdot\!\int_{\mathcal B}(x-z)+\tfrac12\sup_{\mathcal B}\Gamma_{rr}\!\int_{\mathcal B}(r-z_r)^2\\
+\sup_{\mathcal B}|\Gamma_{rt}|\!\int_{\mathcal B}|r-z_r||t-z_t|+\tfrac12\sup_{\mathcal B}\Gamma_{tt}\!\int_{\mathcal B}(t-z_t)^2 .\end{multline*}
$\Gamma(z)$ is enclosed by interval arithmetic and the suprema by interval arithmetic on second-order jets (automatic
differentiation with interval coefficients); $\varphi$, $\gamma$ and their derivatives are enclosed exactly on $\mathcal B$ because
they are bilinear.  On the first column ($r\le r_1$) and the first row ($t\le t_1$) we use $\int_{\mathcal B}\Gamma\le|\mathcal B|\sup_{\mathcal B}\Gamma$, with
the two removable singularities bounded by
\[\frac{\sin^2\!f}{r^2}\le\frac{\pi^2(1-\varphi(r_1,t))^2}{r_1^2},\qquad
\frac{\sin^2\!g}{\sin\vartheta}\le\frac{\tfrac\pi2\,\gamma(r,t_1)^2\,t}{t_1^2\,(1-\vartheta^2/6)}\]
($|\sin x|\le|x|$, $\sin\vartheta\ge\vartheta-\vartheta^3/6$).  With $16\times16$ boxes per regular cell and $8\times8$ per
singular cell, the sum of the centre terms is $2.358823$, of the remainders $2.6\cdot10^{-6}$, of the singular cells
$9.2\cdot10^{-6}$ (all divided by $6$), and the rigorous total is $2.3588347$.
\end{proof}

\begin{remark}\label{rem:upper}
(1) \emph{Checks that are not part of the proof.}  An evaluation that does not use Lemma \ref{lem:G}
($U$ from \eqref{eq:U} in Cartesian coordinates, derivatives by central differences) gives $\cE(U)\approx2.35876\cdot12\pi^2$ and
the degree integral $-1.99994$.  Two coarser trial maps give the rigorous bounds $2.362512$ and $2.360025$.  These values
are consistent with the energy of about $1.18\cdot12\pi^2$ per unit of degree reported in the numerical literature for the
axially symmetric solution of degree two \cite{BS}.
(2) \emph{Degree one.}  The same program with $\chi$ in place of $2\chi$ in \eqref{eq:U} and a trial map close to the
hedgehog ($N=68$, $K=33$, $R=30$) gives $I_1\le1.231865\cdot12\pi^2$.  With Theorem \ref{thm:lower} this confines
$I_1/12\pi^2$ to $[1.189162,\,1.231865]$, compared with $[1,\sqrt2]$ in \eqref{eq:fadd}.
\end{remark}

\subsection{The arithmetic}\label{ss:arith}
Intervals have double precision end points; after every $+,-,\times,/$ the end points are moved outward by one unit in the
last place (file \texttt{ival.py}, $309$ lines).  $\sin$ and $\cos$ are enclosed by Taylor polynomials whose coefficients are
enclosed with exact rational arithmetic, plus the Lagrange remainder; $\pi$ is enclosed from Machin's formula with exact
rationals; cube roots are verified by cubing with directed rounding; the final sum in Proposition \ref{prop:upper} uses a
correctly rounded summation followed by one outward step.

\section{What is not proved}
\begin{enumerate}[leftmargin=2em]
\item Nothing is said about the shape, the symmetry or the uniqueness of the minimiser of degree two, nor about whether
the hedgehog achieves $I_1$.  By Remark \ref{rem:upper}(2), $I_1$ lies within $3.5$ per cent of the hedgehog energy.
\item Nothing follows for $|k|\ge3$.  For $k=3$ one would need a lower bound for $I_1+I_2$ above the energy of a trial map of
degree three, and the present lower bounds are too weak for that.
\item The measure-theoretic facts used in Steps 2 and 4 of the proof of Theorem \ref{thm:level} are quoted from
\cite{MSZ,EG,Ma} and not re-proved.  The existence statement is exactly as reliable as Theorem \ref{thm:Es}, which is
quoted, and as the two programs.
\item Independent verification is missing.  The most useful checks would be: reading Sections \ref{sec:level} and
\ref{sec:oned} (five pages); re-implementing the recursion of Proposition \ref{prop:ind}, which needs only Lemmas
\ref{lem:Xi}--\ref{lem:step}; and re-evaluating the integral of Lemma \ref{lem:G} for the stored map by any rigorous quadrature.
\end{enumerate}

\appendix
\section{Programs, data and logs}\label{app:files}
The supplementary archive contains the following files (Python~3.13, NumPy~2.5; no other dependency for the proofs).
\begin{center}\small
\begin{tabular}{llp{7.4cm}}
\toprule
file & lines & role\\\midrule
\texttt{ival.py} & 309 & interval arithmetic, enclosures of $\sin$, $\cos$, $\pi$ (Section \ref{ss:arith})\\
\texttt{lsb.py} & 157 & lower bounds of $g$, $r$, $\Xi$, $C_l$; minorants by Lemma \ref{lem:cubic}\\
\texttt{step\_cert.py} & 312 & the recursion; Theorem \ref{thm:lower}\\
\texttt{verify\_b2.py} & 283 & upper bound for the stored map; Proposition \ref{prop:upper}\\
\texttt{trial\_c\_exact.npz} & & the map $U$ of Section \ref{sec:upper} (nodes and nodal values)\\
\texttt{trial\_h0\_exact.npz} & & the degree-one map of Remark \ref{rem:upper}(2)\\
\texttt{*.log}, \texttt{SHA256SUMS.txt} & & output of the runs of 16 November 2026; checksums\\
\bottomrule
\end{tabular}
\end{center}
\begin{center}\small
\begin{tabular}{p{8.3cm}lr}
\toprule
command & last line of output & time\\\midrule
\texttt{python3 step\_cert.py 104 0.004 0.025 0.025 0.1 0.04 1e-5 3000 1e9 6 0} & $I_1/(12\pi^2)\ge1.189162$ & 10 min\\
\texttt{python3 verify\_b2.py trial\_c\_exact.npz 16 8 0 2} & $\cE(U)/(12\pi^2)\le2.358834681$ & 10 s\\
\texttt{python3 verify\_b2.py trial\_h0\_exact.npz 16 8 0 1} & $\cE/(12\pi^2)\le1.231864728$ & 13 s\\
\bottomrule
\end{tabular}
\end{center}
The second program of Remark \ref{rem:checks}(1), the floating-point solvers of Remark \ref{rem:checks}(2), the optimiser that
produced the trial maps and the Cartesian cross-check are in the same archive, in a separate folder; they are not needed
for the proofs.

\end{document}